\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={A Laurent-unit obstruction and conditional sparsity for marked lifts in the three-strand braid group},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\ph}{\varphi}
\newcommand{\ttw}[1]{\texttt{#1}}
\newcommand{\ab}[1]{\overline{#1}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ad}{\operatorname{Ad}}

\begin{document}

\title[Marked lifts in the three-strand braid group]{A Laurent-unit obstruction and conditional sparsity for marked lifts in the three-strand braid group}
\author{Fereydoun Memarzanjany}
\date{January 3, 2027}

\begin{abstract}
We study two marked presentations of the three-strand braid group.
Each of two conjugating words must lift a prescribed element using one
height level and a shared extra word from two consecutive levels.
We construct a crossed homomorphism from the free group of extra words
to the integral Laurent polynomials in one variable. A marked epimorphism
with perfect kernel requires the extra word to evaluate to a unit,
independently of the lifts. Among freely reduced words of length $n$
admitting lifts, the proportion passing this test is $O_A(n^{-A})$ for
every $A>0$. This holds also among all reduced words and on each fixed
projection fibre, with a fibre-dependent constant, along nonempty spheres
of positive length. All 32 marked examples admit lifts. The unit test
rules out perfect kernels in 26 cases. Finite-field tests rule them out
in the remaining six.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $G=H\rtimes_\ph\Z$ be a free-by-cyclic group with finitely generated free
kernel $H$ and stable letter $T$ acting by $\ph=\Ad_T|_H$. Consider a finite
presentation with distinguished letter $T$, height-zero generators
$X_1,\dots,X_m$, and $m$ conjugate relations $T X_i C_i T^{-1}=C_i$ whose words
$C_i$ map to prescribed elements $G_i\in H$ satisfying $\ph(x_i G_i)=G_i$,
where $x_i$ is the prescribed image of $X_i$ in $H$. When can the conjugating
words $C_i$ be lifted so that the resulting marked homomorphism to $G$ is an
isomorphism, or more generally an epimorphism with perfect kernel?

A single additional word can change the problem substantially.
For the markings below, either level alone misses some target, but
adding a suitable word makes both targets accessible. Even then the
images do not specify the lifts. The abstract free group on the three
available generators surjects onto a free group of rank two. Its kernel
is nontrivial by abelianization and infinite by torsion-freeness.
When the three generators are free in the ambient group this already
gives infinitely many distinct choices. We seek a test that detects
failure for all those choices at once.

We analyze two concrete markings of the three-strand braid group
$B_3=\langle a,b\mid aba=bab\rangle$ in this two-level regime. Let
$\operatorname{exp}:B_3\to\Z$ be the exponent-sum homomorphism sending $a$ and
$b$ to $1$, and let $H=\ker(\operatorname{exp})$. Setting $u=ba^{-1}$ and
$v=aba^{-2}$, the substitution $b=ua$ rewrites $aba=bab$ as
$u(a^2 u a^{-2})=a u a^{-1}$. Adjoining $v=a u a^{-1}$ gives precisely
the two conjugation relations $(u,v)\mapsto(v,u^{-1}v)$ for $a$.
This substitution has inverse $(u,v)\mapsto(uv^{-1},u)$ on the free
group. Hence this is a semidirect product presentation with
$H=F(u,v)$.

\begin{definition}\label{def:markings}
For $k\in\{2,3\}$, define elements of $B_3$ by
\begin{equation}\label{eq:marks}
\begin{aligned}
 U&=a^{-1} b^{-(k+1)} a^{k+1},&
 V&=a^{-(k+1)} b^k,&
 T&=b^{-(k+1)} a^k,\\
 x_1&=U T^{-1},&
 x_2&=T^{-1} V,&
 (g_1,g_2)&=(a^{-1} T^{-1}, V T^{-1}).
\end{aligned}
\end{equation}
Here $\operatorname{exp}(T)=-1$, so $H$ and $T$ generate $B_3$. In the
semidirect decomposition $B_3=H\rtimes_\ph\langle T\rangle$ we assign height
$+1$ to $T$, write $\ph=\Ad_T|_H$, and set $G_i=\ph(g_i)$ for $i\in\{1,2\}$.
\end{definition}

In Definition~\ref{def:markings}, every $x_i,g_i,G_i$ has exponent sum zero and
lies in $H$. To see that $x_i=g_i G_i^{-1}$, first compute
$g_1 G_1^{-1}=a^{-1}(T a)T^{-1}=U T^{-1}=x_1$, while the half-twist
$\Delta=aba=bab$ satisfies $b\Delta=\Delta a$ and $a\Delta=\Delta b$, giving
$T V T=b^{-(k+1)}(\Delta^{-1}a)a^k=\Delta^{-1}=a^{-(k+1)}(\Delta^{-1}b)b^k=V T V$
and hence $g_2 G_2^{-1}=V T V^{-1} T^{-1}=T^{-1}V=x_2$. Writing capital
\ttw{U} and \ttw{V} for $u^{-1}$ and $v^{-1}$, the reduced spellings in
$H=F(u,v)$ are
\begin{equation}\label{eq:strings}
\begin{array}{c|cc|cc}
k & x_1 & x_2 & g_1 & g_2 \\ \hline
2 & \ttw{uuVV} & \ttw{uVVuuVV} & \ttw{uVUV} & \ttw{uVUVUV} \\
3 & \ttw{uuVUV} & \ttw{uVUVuuVUV} & \ttw{uVUvUV} & \ttw{uVUvUVUvUV}
\end{array}
\end{equation}

\begin{definition}\label{def:corridors}
Fix $k\in\{2,3\}$. Let $F=F(X,Y,P,Q)$ be free of rank four, write
$(X_1,X_2)=(X,Y)$, and define $\pi:F\to H$ by
$\pi(X,Y,P,Q)=(x_1,x_2,\ph(x_1),\ph(x_2))$. For a word $w\in F$ and a side
$s\in\{\mathcal L,\mathcal R\}$, a \emph{lift pair} on side $s$ is a pair of
elements $(C_1,C_2)$ in $F$ satisfying $\pi(C_i)=G_i$ ($i=1,2$) and
\begin{equation}\label{eq:sides}
 \mathcal L:\ C_i\in\langle X,Y,w\rangle,\qquad
 \mathcal R:\ C_i\in\langle P,Q,w\rangle
 \qquad (i=1,2).
\end{equation}
Substituting $(T X T^{-1}, T Y T^{-1})$ for $(P,Q)$ in $C_1,C_2$ produces words
$\widetilde{C}_1,\widetilde{C}_2$ in $F(T,X,Y)$ and the marked presentation
\begin{equation}\label{eq:presentation}
 S=\langle T,X,Y\mid T X_i \widetilde{C}_i T^{-1}=\widetilde{C}_i\ (i=1,2)\rangle,
\end{equation}
together with the homomorphism $f:S\to B_3$ sending $(T,X,Y)\mapsto(T,x_1,x_2)$.
Set $J_{\mathcal L}=\langle x_1,x_2\rangle\le H$ and
$J_{\mathcal R}=\ph(J_{\mathcal L})\le H$. We call $w\in F$
\emph{$s$-admissible} if $\langle J_s,\pi(w)\rangle=H$.
\end{definition}

Since $\ph(x_iG_i)=G_i$, the map $f$ respects the relations.
Here are direct checks of the generation statements. In each column
below write $\ttw{A},\ttw{B},\ttw{C},\ttw{D}$ for the four entries of
the indicated tuple, and use lowercase for inverses. Put $x=(x_1,x_2)$,
$g=(g_1,g_2)$ and $G=(G_1,G_2)$. In all three tuples $\ttw{AAb}=u$.
The following words all reduce to $v$ in their respective columns.
\begin{equation}\label{eq:gen}
\begin{array}{c|ccc}
 k &(x,\ph x)&(x,G)&(x,g)\\ \hline
 2 & \ttw{CdBaa} & \ttw{Cda} & \ttw{AbCdC}\\
 3 & \ttw{DcDcdAAb} & \ttw{AbACCda} & \ttw{cDcAAb}
\end{array}
\end{equation}
These identities follow by cancellation using \eqref{eq:strings},
$G_i=x_i^{-1}g_i$ and the spellings of $\ph x$ in Section~\ref{sec:counts}.
The first column gives $\pi(F)=H$ and $H\le f(S)$, hence $f(S)=B_3$.
The second column and the image of the third under $\ph$ give
$\langle J_s,G_1,G_2\rangle=H$ on both sides. Thus a lift pair
exists exactly when $w$ is $s$-admissible. The image of $J_s$ in
$H_{\rm ab}$ has index two by the determinants in Remark~\ref{rem:parity},
so either level alone fails. For admissible $w$ the corresponding
three generators in \eqref{eq:sides} are freely independent. Indeed the
two level letters generate a free factor, and an element outside this
factor generates with it a free product with an infinite cyclic group.
To see this, strip initial and terminal strings of level letters from
$w$, leaving a nonempty word starting and ending outside that alphabet.
Each nonzero power still starts and ends outside, by cyclic reduction.
Consequently a reduced alternating product with nontrivial level
words cannot vanish.

Word length $|w|$ in $F$ denotes the number of letters after free reduction,
counting each freely reduced word (with its chosen endpoints) individually. For
$n\ge 0$ let $S_n$ denote the sphere of freely reduced words of length $n$ in
$F$.

\begin{theorem}\label{thm:main}
For each marking $k\in\{2,3\}$ and each side $s\in\{\mathcal L,\mathcal R\}$,
there is an explicit crossed homomorphism $h_s:F\to\Z[z^{\pm 1}]$, defined in
\eqref{eq:weights}--\eqref{eq:table}, with the following properties.
\begin{enumerate}
\item \emph{(Lift-independent Laurent-unit obstruction.)} Let $w\in F$ be any
word and $(C_1,C_2)$ be any lift pair on side $s$, represented by arbitrary
words in the three generators of \eqref{eq:sides}. If $\ker(f:S\to B_3)$ is
perfect, then $h_s(w)=\pm z^j$ for some $j\in\Z$.
\item \emph{(Conditional superpolynomial sparsity.)} Fix $A>0$. Among freely
reduced $s$-admissible words of length $n\ge 1$, the proportion satisfying
$h_s(w)\in\{\pm z^j:j\in\Z\}$ is $O_A(n^{-A})$ across all nonempty spheres.
The same estimate $O_A(n^{-A})$ holds among all freely reduced words of length
$n\ge 1$, and for each fixed $t_0\in H$ the estimate $O_{A,t_0}(n^{-A})$ holds
within the projection fibre $\{w\in S_n:\pi(w)=t_0\}$ across all lengths
$n\ge 1$ for which that fibre sphere is nonempty, where the implied constant
may depend on $t_0$ as well as on $A$, $k$, and $s$.
\end{enumerate}
\end{theorem}

If the test fails, no lift gives an isomorphism with the prescribed
marking, since the trivial group is perfect. The
proof uses two consecutive levels. Retaining an
auxiliary generator linearizes the metabelian Fox matrix in $T$, and a
marking-specific character-derivation pair annihilates both target words
$G_1,G_2$ simultaneously, eliminating the choice of lifts. To bound the
passing proportion, we vary disjoint blocks without changing the
projection. For each fixed $r$ these changes supply $r$ independent
Laurent polynomials on all but an exponentially small fraction of
sufficiently long words in each conditioning set.

\begin{remark}\label{rem:scope}
Several boundaries of Theorem~\ref{thm:main} are essential. First, the
unit condition $h_s(w)=\pm z^j$ is necessary but not sufficient for a perfect
kernel. Table~\ref{tab:words} exhibits admissible words (such as index $2$) with
$h_s(w)=\pm z^j$ for which finite-field calculations rule out a perfect
kernel for every lift. Second, we count reduced words separately even
if they generate the same subgroup in \eqref{eq:sides}. Proposition~\ref{prop:sparsity-limits} gives exponentially many
distinct allowed subgroups along a sequence of lengths in one fibre. Third, $n^{-A}$ requires $n>0$,
and a conditional proportion requires a nonempty sphere. For $k=3$ each
fibre occupies only one parity of lengths (Remark~\ref{rem:parity}).
Fourth, the marking index
$k\in\{2,3\}$ always retains width $m=2$ (two conjugating relations). In
Proposition~\ref{prop:controls}(2) we exhibit a width-three ($m=3$) mixed-level
presentation whose height-zero images generate a proper index-two subgroup of
$H$ yet which is isomorphic to $B_3$. Accordingly, Theorem~\ref{thm:main} makes
no claim regarding unrestricted presentations, Andrews--Curtis equivalence, or
topological concordance.
\end{remark}

\section{Methodology}\label{sec:methodology}

Fox's product, inverse and chain rules
\cite[pp.~549, 552, (1.2)$'$, (1.6), (2.6)]{fox1953} give the matrices
in Section~\ref{sec:pencil}. Wada's deleted-column construction yields
a presentation-independent rational invariant up to units under his
coefficient hypotheses \cite[\S3, pp.~243--246, Theorem~1]{wada1994}.
For fibered knots, Goda, Kitano and Morifuji obtain a quotient of monic
polynomials for torsion associated to an $\mathrm{SL}(2n,F)$
representation over a field \cite[Theorem~3.1, p.~55]{godakitanomorifuji2005}.
Kitano and Morifuji prove polynomiality for nonabelian
$\mathrm{SL}(2,F)$ representations of knot groups and monicity with degree
$4g-2$ in the fibered case of genus $g$
\cite[Theorems~1.1 and 3.2, pp.~180, 183]{kitanomorifuji2005}.
These comparisons motivate examining both extreme coefficients.
We prove the needed statement for an epimorphism by comparing
derivations that vanish on $T$, with coefficients over each specialized
Laurent polynomial ring.

The counting argument uses Stallings folding
\cite[Corollary~4.4 and Algorithm~5.4]{stallings1983}.
Delgado and Silva describe the words that complete a subgroup to a
generating set \cite[proof of Lemma~5.7, (5.2), p.~1:16]{delgadosilva2020}.
We include the two-path argument. Puder relates the growth of walks
and non-backtracking walks ending in a fixed subset of a regular tree
\cite[Theorem~1.2]{puder2026}. Here the required quantity is a
proportion within a sphere. We obtain it by inserting words of trivial
projection and varying disjoint blocks.

\subsection*{Contributions and data}
Fereydoun Memarzanjany supplied the research setting and earlier project
material. Anthropic Claude Opus~5.5 produced the finite test list and
reported earlier exclusions for twenty entries. Google Gemini Neon
contributed to earlier determinant calculations and the width-three
example. OpenAI GPT-6.3 Astra developed the linear pencil, the
target-annihilating derivation, the conditional counting argument and
the first supporting code. Google Gemini~4 Carbon expanded the proofs,
checked examples and drafted the preceding manuscript.
A separate OpenAI GPT-6.3 Astra review of that draft checked the
arguments, data and literature. That reviewer prepared the 17-page
correction, including the generation certificates, sign corrections,
index computation, reference corrections and additional checking code.
A subsequent Astra review proposed the three sparsity deductions in
Proposition~\ref{prop:sparsity-limits}, and another reconstructed the
proofs, tested the calculations, checked the literature, wrote the
insertion and derived the parity refinement in
Remark~\ref{rem:passing-parity}. Separate Astra sessions reviewed the
insertion, integrated the 19-page edition and checked the full text.

All computational inputs and instructions appear below.
The internal Lean~4.34.1 theorem
{\small\texttt{twelveCorridors\allowbreak NoExactWada}}
concerns the fixed entries of Table~\ref{tab:words} with indices
$2,3,4,6,7,8,9,12,15,20,23,25$. For a different $12\times12$
determinant it excludes every unit multiple of $Z^n(Z-1)^2$
for $n\ge0$, where $Z$ represents the sixth power of the shift.
Our proofs are independent of that calculation. We claim no formal
verification of the group-to-module argument, unit test or counting
theorem and no priority for the finite list.

\section{Linearization by retaining the extra generator}\label{sec:pencil}

Let $R=\Z[H_{\mathrm{ab}}]=\Z[A^{\pm 1},B^{\pm 1}]$, where $A=\ab{u}$ and
$B=\ab{v}$ denote the images of $u,v\in H$ in $H_{\mathrm{ab}}$. Because $b=ua$
with $u\in H$ and $H_{\mathrm{ab}}$ is abelian, conjugation by $b$ induces the
same automorphism on $H_{\mathrm{ab}}$ as conjugation by $a$. Consequently
$T=b^{-(k+1)}a^k$ acts on $H_{\mathrm{ab}}$ identically to $a^{-1}$, so the
ring automorphism $\Phi:R\to R$ induced by $\ph=\Ad_T|_H$ satisfies
\[
 \Phi(A)=A B^{-1},\qquad \Phi(B)=A,\qquad
 \Phi^{-1}(A)=B,\qquad \Phi^{-1}(B)=B A^{-1},
\]
and $\Phi^6=\operatorname{id}_R$ (although $\ph$ itself has infinite order on
$H$). Form the skew Laurent polynomial ring $R[T^{\pm 1};\Phi]$ with
commutation rule $T r=\Phi(r)T$ for all $r\in R$.

For any free group $F_m=F(Y_1,\dots,Y_m)$ equipped with a homomorphism into
$H$, let $\nabla:F_m\to R^{1\times m}$ denote the row of Fox free derivatives
evaluated in $R$, determined by sending $Y_q$ to the $q$th standard basis row
$e_q$ and extending via \cite[p.~549, (1.2)$'$, (1.6)]{fox1953}
\begin{equation}\label{eq:product}
 \nabla(cd)=\nabla c+\ab{c}\,\nabla d,\qquad
 \nabla(c^{-1})=-\ab{c}^{-1}\nabla c.
\end{equation}
Since $\nabla(c c^{-1})=0$, $\nabla$ depends only on the group element in
$F_m$ for every spelling. By induction on word
length, substituting words $Y_q\mapsto W_q$ multiplies $\nabla$ on the right by
the Jacobian matrix whose $q$th row is $\nabla W_q$
\cite[p.~552, (2.6)]{fox1953}. For $w\in F=F(X,Y,P,Q)$ evaluated along
$\pi:F\to H$, write $\nabla w=(A_w,B_w)$ with $A_w,B_w\in R^{1\times 2}$
recording the $(X,Y)$- and $(P,Q)$-derivatives respectively.

Now fix $w\in F$, a side $s\in\{\mathcal L,\mathcal R\}$, and any lift pair
$(C_1,C_2)$ on side $s$. Write $\widetilde{w}=w(X,Y,TXT^{-1},TYT^{-1})$ in
$F(T,X,Y)$.
\begin{itemize}
\item On side $\mathcal L$, choose any words $L_1,L_2\in F(X,Y,Z)$ such that
$C_i=L_i(X,Y,w)$ in $F$. Adjoining the generator $Z$ and relation
$Z=\widetilde{w}$ to \eqref{eq:presentation} is a Tietze equivalence mapping
$Z$ to $\zeta:=\pi(w)\in H$, under which $\widetilde{C}_i=L_i(X,Y,Z)$ and
$L_i(x_1,x_2,\zeta)=G_i$.
\item On side $\mathcal R$, choose any words $L_1,L_2\in F(X,Y,Z)$ such that
$C_i=L_i(P,Q,w)$ in $F$. Adjoining $Z$ and the relation
$T Z T^{-1}=\widetilde{w}$ (equivalently $Z=T^{-1}\widetilde{w}T$) to
\eqref{eq:presentation} is a Tietze equivalence mapping $Z$ to
$\zeta:=\ph^{-1}(\pi(w))\in H$. Since conjugation by $T$ is a homomorphism,
$T L_i(X,Y,Z)T^{-1}=L_i(TXT^{-1},TYT^{-1},TZT^{-1})=\widetilde{C}_i$, so
$\ph(L_i(x_1,x_2,\zeta))=G_i=\ph(g_i)$ and hence $L_i(x_1,x_2,\zeta)=g_i$.
Conjugating $T X_i(T L_i T^{-1})T^{-1}=T L_i T^{-1}$ by $T^{-1}$ rewrites the
first two relations equivalently as $X_i T L_i T^{-1}=L_i$.
\end{itemize}
In both cases $S$ is presented on generators $(T,X,Y,Z)$ by the three ordered
relations
\begin{equation}\label{eq:equations}
\begin{array}{c|cc}
\text{Side} & \text{Relations $i=1,2$} & \text{Relation $3$} \\ \hline
\mathcal L & T X_i L_i(X,Y,Z) T^{-1} = L_i(X,Y,Z) & Z = \widetilde{w} \\
\mathcal R & X_i T L_i(X,Y,Z) T^{-1} = L_i(X,Y,Z) & T Z T^{-1} = \widetilde{w}.
\end{array}
\end{equation}

Let $F_i=\nabla_{(X,Y,Z)}(L_i)\in R^{1\times 3}$ be the Fox derivative row of
$L_i$ evaluated at $(x_1,x_2,\zeta)\in H^3$. Differentiate the left-hand side
minus the right-hand side of each relation in \eqref{eq:equations} with respect
to $(X,Y,Z)$ in $R[T^{\pm 1};\Phi]$, assigning zero derivative to $T$, and move
$T$ to the right via $T r=\Phi(r)T$. Because $T\ab{x}_j T^{-1}=\Phi(\ab{x}_j)$
and $\nabla_{(X,Y,Z)}(T X_j T^{-1})=T e_j=e_j T$ ($j=1,2$), the chain rule
gives $\nabla_{(X,Y,Z)}(\widetilde{w})=(A_w,0)+(B_w,0)T$, and the $3\times 3$
relative Fox matrix takes the linear form $M_0+M_1 T$ with
\begin{equation}\label{eq:pencil}
\begin{array}{cc|cc}
\text{Side} & \text{Row} & M_0 & M_1 \\ \hline
\mathcal L & i\in\{1,2\} & -F_i & e_i+\Phi(\ab{x}_i)\Phi(F_i) \\
 & 3 & (-A_w,1) & (-B_w,0) \\ \hline
\mathcal R & i\in\{1,2\} & e_i-F_i & \ab{x}_i\Phi(F_i) \\
 & 3 & (-A_w,0) & (-B_w,1),
\end{array}
\end{equation}
where $(v,c)\in R^{1\times 3}$ denotes concatenation of $v\in R^{1\times 2}$
with $c\in R$.

\begin{lemma}\label{lem:end}
If $\ker(f:S\to B_3)$ is perfect, then one of $\det M_0$ and $\det M_1$ is a
unit of $R$ and the other vanishes identically in $R$.
\end{lemma}

\begin{proof}
Let $\chi:R\to K$ be any ring homomorphism to a field $K$, and set
$D=K[s^{\pm 1}]$. Let $\varepsilon_0,\dots,\varepsilon_5$ be the standard basis
of $D^6$ indexed modulo $6$. Define $\rho:R[T^{\pm 1};\Phi]\to M_6(D)$ by
$\rho(r)(\varepsilon_j)=\chi(\Phi^{-j}r)\varepsilon_j$ for $r\in R$ and
$\rho(T)(\varepsilon_j)=s\varepsilon_{j+1}$. Since
\[
 \rho(T)\rho(r)(\varepsilon_j)
 =s\chi(\Phi^{-j}r)\varepsilon_{j+1}
 =s\chi(\Phi^{-(j+1)}\Phi(r))\varepsilon_{j+1}
 =\rho(\Phi(r))\rho(T)(\varepsilon_j),
\]
$\rho$ is a well-defined ring homomorphism, endowing $N^6=D^6\otimes_D N$ with
a left $B_3$-module structure (through $H_{\mathrm{ab}}\rtimes_\Phi\langle T\rangle$)
for every $D$-module $N$.

Consider derivations $d:S\to N^6$ (satisfying
$d(s_1 s_2)=d(s_1)+f(s_1)\cdot d(s_2)$ for $s_1,s_2\in S$) that vanish on $T$.
From \eqref{eq:equations}, such a derivation is uniquely determined by the
stacked column vector $v=(d(X),d(Y),d(Z))^t\in (N^6)^3=N^{18}$ subject to
$\mathcal{M}_\chi v=0$, where $\mathcal{M}_\chi=\rho(M_0+M_1 T)\in M_{18}(D)$
acts blockwise. Because $D$ is commutative, the $D$-linear map
$\psi:D^{18}\to N$ sending the $q$th standard basis vector of $D^{18}$ to the
$q$th entry of $v$ vanishes on the columns of $\mathcal{M}_\chi^t$ if and only
if $\mathcal{M}_\chi v=0$, giving a natural bijection with
$\Hom_D(\coker\mathcal{M}_\chi^t,N)$. On $\ker f$, $f$ is trivial, so
$d|_{\ker f}:\ker f\to N^6$ is a group homomorphism into an abelian group and
therefore vanishes because $\ker f$ is perfect. Since $f:S\to B_3$ is
surjective, $d$ descends uniquely to a derivation $\bar{d}:B_3\to N^6$ with
$\bar{d}(T)=0$. Conversely every such $\bar{d}$ pulls back along $f$. Thus the two representing modules are isomorphic over $D$.
Indeed the bijection on homomorphisms commutes with every map of
coefficient modules. Applying it and its inverse to the two identity
maps gives mutually inverse module maps by naturality.

Present $B_3$ as $\langle T,u,v\mid T u T^{-1}=\ph(u),\,T v T^{-1}=\ph(v)\rangle$.
Its $2\times 2$ relative Fox pencil is $-J_\ph+I_2 T$, where $J_\ph\in M_2(R)$
is the Fox Jacobian of $\ph$. By the chain rule applied to $\ph\circ\ph^{-1}=\operatorname{id}_H$,
$J_\ph\in\mathrm{GL}_2(R)$, so $\det(-J_\ph)\in R^\times$. Reordering the $12$
coordinates of $(D^6)^2$ by the cyclic index $j\in\Z/6\Z$ conjugates
$\rho(-J_\ph+I_2 T)$ to a $6\times 6$ block matrix of $2\times 2$ blocks having
$\chi(\Phi^{-j}(-J_\ph))$ on the diagonal and $s I_2$ on the cyclic
subdiagonal $(j+1,j)$. Its determinant has nonzero constant term
$\prod_{j=0}^5\chi(\Phi^{-j}\det(-J_\ph))$ and $s^{12}$-coefficient $+1$.
Indeed the leading permutation consists of two disjoint $6$-cycles.
Thus
its exponent span is $12$. Over the principal ideal domain $D=K[s^{\pm 1}]$,
Smith normal form shows that $\dim_K\coker A^t<\infty$ if and only if
$\det A\neq 0$, in which case $\dim_K\coker A^t$ equals the $s$-exponent span of
$\det A$ for any square matrix $A$ over $D$.
Indeed a zero Smith entry gives a free summand. Each nonzero entry
may be scaled to a polynomial with nonzero constant term, whose quotient
has dimension its degree since $s$ is already invertible there.
The degrees add under products. Hence $\det\mathcal{M}_\chi\neq 0$ and $\det\mathcal{M}_\chi$ also
has exponent span $12$.

Reordering the $18$ coordinates of $(D^6)^3$ by the cyclic index $j\in\Z/6\Z$
conjugates $\mathcal{M}_\chi$ to the $6\times 6$ block matrix with $3\times 3$
diagonal blocks $\chi(\Phi^{-j}M_0)$ and cyclic subdiagonal blocks
$s\,\chi(\Phi^{-(j+1)}M_1)$ at $(j+1,j)$. Every permutation contributing a
nonzero term to $\det\mathcal{M}_\chi$ advances the cyclic block index by $0$
or $1$ at each of the $18$ positions, and the sum of advances modulo $6$ is
zero, so $\det\mathcal{M}_\chi$ is supported exclusively on
$\{s^0,s^6,s^{12},s^{18}\}$. Its coefficients at $s^0$ and $s^{18}$ are
$\prod_{j=0}^5\chi(\Phi^{-j}\det M_0)$ and
$-\prod_{j=0}^5\chi(\Phi^{-j}\det M_1)$ respectively. A nonzero polynomial
supported on $\{0,6,12,18\}$ has span $12$ if and only if its extremal
exponents are $(0,12)$ or $(6,18)$. Thus for every specialization
$\chi:R\to K$, \emph{exact\-ly one} of
$\prod_{j=0}^5\chi(\Phi^{-j}\det M_i)$ ($i=0,1$) is nonzero.

Taking $\chi$ to be the inclusion of the integral domain $R$ into its fraction
field $\Q(A,B)$ and using $\Phi\in\operatorname{Aut}(R)$ forces one determinant,
say $\det M_{1-i}$, to vanish identically in $R$, and the other, $\det M_i$, to
be nonzero. For every maximal ideal $\mathfrak{m}\subset R$, applying the same
dichotomy to $\chi:R\twoheadrightarrow R/\mathfrak{m}$ (where
$\chi(\det M_{1-i})=0$) yields
$\prod_{j=0}^5\chi(\Phi^{-j}\det M_i)\neq 0$ in $R/\mathfrak{m}$. The $j=0$
factor gives $\det M_i\notin\mathfrak{m}$. Since $\mathfrak{m}$ was arbitrary,
$\det M_i$ generates the unit ideal of $R$ and hence lies in $R^\times$.
\end{proof}

\section{Eliminating the lift words via a crossed homomorphism}\label{sec:unit}

Let $\Lambda=\Z[z^{\pm 1}]$, whose group of units is
$\Lambda^\times=\{\pm z^j:j\in\Z\}$. For $k\in\{2,3\}$, define a multiplicative
character $\chi:H\to\Lambda^\times$ (and the induced ring homomorphism
$\chi:R\to\Lambda$) by
\begin{equation}\label{eq:weights}
 \chi(u)=\chi(A)=-z^{k-1},\qquad \chi(v)=\chi(B)=z,
\end{equation}
and let $\delta:H\to\Lambda$ be the unique $\chi$-derivation on $H=F(u,v)$
(satisfying $\delta(y_1 y_2)=\delta(y_1)+\chi(y_1)\delta(y_2)$) with generator
values
\begin{equation}\label{eq:delta}
\begin{array}{c|cc}
k & \delta(u) & \delta(v) \\ \hline
2 & -1-z^{-1}+z^{-2} & 1-z^{-1} \\
3 & z-1+z^{-1}-z^{-2}+z^{-3} & -1+2z^{-1}-z^{-2}.
\end{array}
\end{equation}
Equivalently, $\delta(y)$ equals $\chi(\nabla_{(u,v)}y)$ multiplied on the
right by $(\delta(u),\delta(v))^t$ for every $y\in H$. Put
$d=(\delta(x_1),\delta(x_2))^t$ and
$d'=(\delta(\ph x_1),\delta(\ph x_2))^t$ in $\Lambda^2$, and define
$h_{\mathcal L},h_{\mathcal R}:F\to\Lambda$ by
\begin{equation}\label{eq:h}
 h_{\mathcal L}(w)=\chi(B_w)d',\qquad
 h_{\mathcal R}(w)=\chi(A_w)d.
\end{equation}
Both $h_{\mathcal L}$ and $h_{\mathcal R}$ are $(\chi\circ\pi)$-crossed
homomorphisms on $F$. Here $h_{\mathcal L}$ sends $(X,Y,P,Q)$ to
$(0,0,d'_1,d'_2)$, $h_{\mathcal R}$ sends $(X,Y,P,Q)$ to $(d_1,d_2,0,0)$, and
by the chain rule $h_{\mathcal L}(w)+h_{\mathcal R}(w)=\delta(\pi(w))$ for all
$w\in F$. Writing $f_2=z^2-z+1$ and $f_4=z^4-z^3+z^2-z+1$, direct evaluation on
\eqref{eq:strings} yields
\begin{equation}\label{eq:table}
\begin{array}{c|c|cc}
k & (\chi\circ\pi)(X,Y,P,Q) & d_1 & d_2 \\ \hline
2 & (1,-z^{-1},z^{-2},-z^{-4}) & -(z-1)z^{-2} & -f_2 z^{-3} \\
3 & (-1,-z^{-2},-z^{-3},-z^{-7}) & f_2 z^{-3} & f_4 z^{-5}
\end{array}
\qquad
d'=\binom{z^{k-1}d_1}{d_2},
\end{equation}
together with the simultaneous target annihilation
\[
 \delta(G_1)=\delta(G_2)=0\qquad (k\in\{2,3\}).
\]
One checks \eqref{eq:table} and $\delta(G_i)=0$ rapidly either from
\eqref{eq:strings} and $G_i=x_i^{-1}g_i$, or by writing $T=h a^{-1}$ with
$h=T a\in H$ and differentiating $\ph(y)=h(a^{-1}y a)h^{-1}$ via
\eqref{eq:product}. Moreover, in both rows of \eqref{eq:table}, the entries of
$d$ generate the unit ideal of $\Lambda$ (and hence so do the entries of $d'$,
since $z^{k-1}\in\Lambda^\times$). For $k=2$,
$-z^3 d_2+z\cdot z^2 d_1=f_2-z(z-1)=1$. For $k=3$,
$(1-z^3)z^3 d_1+z\cdot z^5 d_2=(1-z^3)f_2+z f_4=1$.

\begin{proof}[Proof of Theorem~\ref{thm:main}(1)]
Let $w\in F$ and let $(C_1,C_2)$ be any lift pair on side $s$, represented by
arbitrary words $L_1,L_2\in F(X,Y,Z)$ in \eqref{eq:equations}. Form the columns
$D=(d_1,d_2,\delta(\zeta))^t\in\Lambda^3$ and
$D'=(d'_1,d'_2,\delta(\ph\zeta))^t\in\Lambda^3$. Since
$L_i(x_1,x_2,\zeta)$ equals $G_i$ on $\mathcal L$ and $g_i$ on $\mathcal R$,
while $L_i(\ph x_1,\ph x_2,\ph\zeta)$ equals $\ph(G_i)$ on $\mathcal L$ and
$\ph(g_i)=G_i$ on $\mathcal R$, the Fox chain rule gives
\[
 \chi(F_i)D=\begin{cases}\delta(G_i)=0 & (s=\mathcal L),\\ \delta(g_i) & (s=\mathcal R),\end{cases}
 \qquad
 \chi(\Phi(F_i))D'=\begin{cases}\delta(\ph G_i) & (s=\mathcal L),\\ \delta(G_i)=0 & (s=\mathcal R).\end{cases}
\]
On $\mathcal L$, row $i\in\{1,2\}$ of $\chi(M_1)D'$ is
$\delta(\ph x_i)+\chi(\ph x_i)\delta(\ph G_i)=\delta(\ph(x_i G_i))=\delta(G_i)=0$.
On $\mathcal R$, $g_i=x_i G_i$ gives
$\delta(g_i)=\delta(x_i)+\chi(x_i)\delta(G_i)=\delta(x_i)$, so row $i$ of
$\chi(M_0)D$ is $\delta(x_i)-\delta(g_i)=0$. Using
$\delta(\pi w)=h_{\mathcal L}(w)+h_{\mathcal R}(w)$ in row $3$ of
\eqref{eq:pencil} yields in all four cases
\begin{equation}\label{eq:twoends}
\begin{array}{c|cc}
\text{Side} & \chi(M_0)D & \chi(M_1)D' \\ \hline
\mathcal L & h_{\mathcal L}(w)e_3^t & -h_{\mathcal L}(w)e_3^t \\
\mathcal R & -h_{\mathcal R}(w)e_3^t & h_{\mathcal R}(w)e_3^t.
\end{array}
\end{equation}
If $\ker f$ is perfect, Lemma~\ref{lem:end} implies that either
$\chi(M_0)\in\mathrm{GL}_3(\Lambda)$ or $\chi(M_1)\in\mathrm{GL}_3(\Lambda)$.
Because the first two entries of $D$ and of $D'$ already generate $\Lambda$,
multiplying $D$ or $D'$ by a matrix in $\mathrm{GL}_3(\Lambda)$ preserves
generation of the unit ideal $\Lambda$. By \eqref{eq:twoends}, the principal
ideal $(h_s(w))$ equals $\Lambda$, so $h_s(w)\in\Lambda^\times=\{\pm z^j:j\in\Z\}$.
\end{proof}

\section{Conditional growth rates and superpolynomial sparsity}\label{sec:counts}

Throughout Sections~\ref{sec:counts} and~\ref{sec:data} lowercase \ttw{x},\ttw{y},\ttw{p},\ttw{q} denote the inverses
of $X,Y,P,Q$ in $F$. Direct substitution of \eqref{eq:strings} and
\[
 (\ph x_1,\ph x_2)=\begin{cases}
 (\ttw{vuuVUVUV},\,\ttw{uVUVUV}) & (k=2),\\
 (\ttw{vuVuuVUvUVUvUV},\,\ttw{uVUvUVUvUV}) & (k=3)
 \end{cases}
\]
verifies that the cyclically reduced word of even length $10$
\begin{equation}\label{eq:K}
 K=\ttw{yQpxQPqqYX}\in F
\end{equation}
satisfies $\pi(K)=1$ for both markings $k\in\{2,3\}$, while \eqref{eq:table}
gives the nonzero evaluation
\begin{equation}\label{eq:jump}
 h_{\mathcal R}(K)=-h_{\mathcal L}(K)=
 \begin{cases}
 -(z-1)^2 z^{-3} & (k=2),\\
 (z-1)(2z^5+z^3+1)z^{-5} & (k=3).
 \end{cases}
\end{equation}
For any two freely reduced words $w_1,w_2\in F$, a connector $c K c^{-1}$ of
fixed even length $b:=12$ joins $w_1$ and $w_2$ without free cancellation
whenever the single letter $c\in\{X^{\pm 1},Y^{\pm 1},P^{\pm 1},Q^{\pm 1}\}$
avoids $Y$ (from the start \ttw{y} of $K$), $X$ (from the end \ttw{X} of $K$),
the inverse of the last letter of $w_1$ (if $w_1\neq 1$), and the first letter
of $w_2$ (if $w_2\neq 1$). At most four of the eight letters are excluded, so
at least four valid choices always exist. We fix the earliest valid choice in a
fixed alphabet order whenever forming a join $w_1(c K c^{-1})w_2$. Note that
$\pi(c K c^{-1})=1$.

For each of the three conditioning sets in Theorem~\ref{thm:main}(2)---all
reduced words, $s$-admissible reduced words, or a fixed fibre
$\{w\in F:\pi(w)=t_0\}$ ($t_0\in H$)---let $a_n$ denote the
number of words in the set of length $n$. Notice that membership in each set
depends only on free reduction and on $\pi(w)$.

\begin{remark}\label{rem:parity}
Let $e_u,e_v:H\to\Z$ be the exponent-sum homomorphisms in $u,v$. From
\eqref{eq:strings}, the abelianized images $(e_u(\pi L),e_v(\pi L))$ of
$L\in\{X,Y,P,Q\}$ are $(2,-2),(3,-4),(0,-2),(-1,-3)$ for $k=2$ and
$(1,-2),(1,-4),(-1,-1),(-3,-1)$ for $k=3$. We record three consequences.
\begin{enumerate}
\item For $k=3$, every generator of $F$ has odd $e_u$-exponent, so
$|w|\equiv e_u(\pi(w))\pmod 2$ for every reduced word $w\in F$. Thus each fibre
$\pi^{-1}(t_0)$ is supported entirely on the single parity class
$n\equiv e_u(t_0)\pmod 2$, and every sphere of the opposite parity is empty.
\item For $k=2$, $w_1=X Q^2 P^{-4}$ has odd length $7$ and trivial image in
$H_{\mathrm{ab}}$, so $\pi(w_1)\in[H,H]=\pi([F,F])$. Choosing $c\in[F,F]$
(necessarily of even length) with $\pi(c)=\pi(w_1)$ gives a reduced word in
$\ker\pi$ of odd length by reducing $w_1c^{-1}$, whence every fibre $\pi^{-1}(t_0)$ eventually populates
both parities.
\item For all reduced words ($a_n=8\cdot 7^{n-1}$ for $n\ge 1$) and for all
four $s$-admissible sets, both parities occur for all sufficiently large $n$.
Table~\ref{tab:words} and the generation checks in
Proposition~\ref{prop:list} supply a first example in each case.
Left-multiplying an $s$-admissible reduced word by a non-cancelling letter from
$\{X^{\pm 1},Y^{\pm 1}\}$ on $\mathcal L$ (or $\{P^{\pm 1},Q^{\pm 1}\}$ on
$\mathcal R$) increases length by $1$ and multiplies $\pi(w)$ on the left by an
element of $J_s$, preserving $\langle J_s,\pi(w)\rangle=H$.
\end{enumerate}
Because $k=3$ fibres inhabit a single parity class, using even-length
connectors ($b=12$) and even-length substitution blocks in
Lemma~\ref{lem:pattern} and \eqref{eq:blocks} is essential to stay within
nonempty spheres.
\end{remark}

\begin{lemma}\label{lem:twopath}
For each $k\in\{2,3\}$ and $s\in\{\mathcal L,\mathcal R\}$, the pointed
Stallings folded core graph $(\Gamma(J_s),\odot)$ over $\{u,v\}$ has at least
two vertices. Every freely reduced word $h\in F(u,v)$ satisfying
$\langle J_s,h\rangle=H$ decomposes without cancellation as $h=u_1 u_2$, where
$u_1$ is the label of a reduced path in $\Gamma(J_s)$ starting at $\odot$ and
$u_2$ is the label of a reduced path in $\Gamma(J_s)$ ending at $\odot$.
\end{lemma}

\begin{proof}
The two columns of exponent sums for $x_1,x_2$ in
Remark~\ref{rem:parity} have determinant $-2$ for both markings.
Applying $\Phi$ preserves this index. A one-vertex folded graph
represents a subgroup generated by a subset of the basis, with
abelian index one or infinite. Thus our graphs have at least two
vertices. Direct folding gives $2,2,3,4$ vertices respectively for
$(2,\mathcal L),(2,\mathcal R),(3,\mathcal L),(3,\mathcal R)$.

The splitting is the necessary direction of
\cite[proof of Lemma~5.7, (5.2), p.~1:16]{delgadosilva2020}.
We recall its proof using \cite[Corollary~4.4 and Algorithm~5.4]{stallings1983}.

Write $h=u_1 u_0 u_2$
without cancellation, where $u_1$ is the longest prefix of $h$ readable in
$\Gamma(J_s)$ from $\odot$ (ending at $p\in V(\Gamma(J_s))$) and $u_2$ is the
longest suffix of $u_0 u_2$ readable in $\Gamma(J_s)$ into $\odot$ (starting at
$q\in V(\Gamma(J_s))$). Suppose for contradiction that $|u_0|\ge 1$, and attach
a subdivided directed path $p\xrightarrow{u_0}q$ to $\Gamma(J_s)$. By
maximality of $u_1$ and $u_2$ and free reduction of $u_0$, no interior vertex
of $u_0$ folds, the initial edge of $u_0$ does not match any
$\Gamma(J_s)$-edge leaving $p$, and the terminal edge of $u_0$ does not match
any $\Gamma(J_s)$-edge entering $q$. If $p\neq q$, no fold is possible
anywhere, leaving a folded core graph with
$|V(\Gamma(J_s))|+|u_0|-1\ge 2$ vertices. If $p=q$, write
$u_0=w_0 m_0 w_0^{-1}$ without cancellation so that $m_0$ is nonempty and its
first letter is not the inverse of its last. Folding $w_0$ against $w_0^{-1}$
attaches at $p$ a stem of length $|w_0|$ carrying a loop of length $|m_0|\ge 1$,
after which no further fold is possible and
$|V(\Gamma(J_s))|+|w_0|+|m_0|-1\ge 2$ core vertices remain. In neither case
does the folded graph collapse to the one-vertex rose of $H$, contradicting
$\langle J_s,h\rangle=H$. Thus $u_0$ is empty and $h=u_1 u_2$.
\end{proof}

\begin{lemma}\label{lem:rate}
For each of the three conditioning sets there exists $\lambda>1$ such that
$a_n^{1/n}\to\lambda$ along nonempty spheres, and every parity $p\in\{0,1\}$
that occurs at some length occurs at all sufficiently large lengths
$n\equiv p\pmod 2$.
\end{lemma}

\begin{proof}
First consider $b_n=|\{w\in S_n:\pi(w)\in J\}|$ for an arbitrary subgroup
$J\le H$. Deterministic length-$b$ joining recovers both factors at fixed
lengths, so $b_{m+n+b}\ge b_m b_n$ for all $m,n\ge 0$. For every $j\ge 1$, the
word $Q^j K Q^{-j}$ is freely reduced of even length $10+2j$ with trivial
projection. Moreover $c K c^{-1}\in\ker\pi$ is reduced for all six letters
$c\notin\{X,Y\}$, giving $b_{12}\ge 6$ and $b_{2l}\ge 1$ for all $2l\ge 12$.
Hence $c_l:=b_{2l-b}$ satisfies $c_{l_1+l_2}\ge c_{l_1}c_{l_2}$ for $l_i\ge 6$
and $c_l\ge 1$ for all $l\ge 12$, with $c_{12}\ge 6$. Fixing any $q_0\ge 12$ and
writing $l=q q_0+r$ with $12\le r<12+q_0$ gives $c_l\ge c_{q_0}^q c_r\ge c_{q_0}^q$,
so $\lim_{l\to\infty} c_l^{1/(2l)}=\sup_{q_0\ge 12} c_{q_0}^{1/(2q_0)}=:\lambda\ge 6^{1/24}>1$,
and shifting by $b=12$ gives $b_{2m}^{1/(2m)}\to\lambda$. Because $2n+b$ is
even for every integer $n\ge 1$, $b_n\le b_{2n+b}^{1/2}$ implies
$\limsup_{n\to\infty} b_n^{1/n}\le\lambda$ across all integers $n$.

For all reduced words, take $J=H$ (indeed $\lambda=7$). For a fixed fibre
$\pi^{-1}(t_0)$, take $J=\{1\}$. For each parity $p\in\{0,1\}$ attained by some
fixed word $w_p\in\pi^{-1}(t_0)$ of length $n_p\equiv p\pmod 2$, every
$n\equiv p\pmod 2$ with $n\ge n_p+24$ has $n-n_p-b$ and $n+n_p+b$ even and at
least $12$. Joining $w_p$ to words in $\pi^{-1}(1)$ of length $n-n_p-b$, and
joining words in $\pi^{-1}(t_0)$ of length $n$ to $w_p^{-1}\in\pi^{-1}(t_0^{-1})$,
yields $b_{n-n_p-b}\le a_n\le b_{n+n_p+b}$. Both bounds are positive and their
$n$th roots converge to $\lambda$ (note that $\lambda=\lambda_{\ker\pi}$ is
independent of $t_0$, whereas $n_p$ depends on $t_0$).

Finally, for $s$-admissible words take $J=J_s$. By Remark~\ref{rem:parity}(3)
both parities occur. Fixing an $s$-admissible witness $w_p$ in each parity $p$
and joining $u\in\pi^{-1}(J_s)$ of even length $n-|w_p|-b$ on the left of $w_p$
preserves $\langle J_s,(\pi u)(\pi w_p)\rangle=\langle J_s,\pi w_p\rangle=H$,
giving $a_n\ge b_{n-|w_p|-b}>0$ for $n\ge |w_p|+24$ and
$\liminf_{n\to\infty} a_n^{1/n}\ge\lambda$. For the matching upper bound, fix a
path $\gamma_v$ in $\Gamma(J_s)$ from $\odot$ to each $v\in V(\Gamma(J_s))$. By
Lemma~\ref{lem:twopath}, the reduced image $h=\pi(w)$ of every $s$-admissible
word $w=\ell_1\cdots\ell_n\in S_n$ splits without cancellation as $h=u_1 u_2$
with $u_1\in J_s\gamma_p$ and $u_2\in\gamma_q^{-1}J_s$ ($p,q\in V(\Gamma(J_s))$).
In the Cayley tree of $H=F(u,v)$, the vertex $u_1$ lies on the geodesic $[1,h]$,
so the concatenated walk through $p_i=\pi(\ell_1\cdots\ell_i)$ ($0\le i\le n$),
whose steps have length at most $M_{\max}:=\max_{L\in\{X,Y,P,Q\}}|\pi(L)|_H$,
must pass through $u_1$ on some segment $[p_{i-1},p_i]$. Hence $p_i=u_1\delta$
for some $\delta\in H$ with $|\delta|_H\le M_{\max}$. Splitting $w=w_1 w_2$ at
index $i$ places $\pi(w_1)=p_i\in J_s(\gamma_p\delta)$ and
$\pi(w_2)=p_i^{-1}h=\delta^{-1}u_2\in(\delta^{-1}\gamma_q^{-1})J_s$, ranging
over fixed finite lists $\mathcal{R}_1,\mathcal{R}_2\subset H$ of coset
representatives. Fixing a reduced lift in $F$ for the inverse of each
$r\in\mathcal{R}_1$ and $r'\in\mathcal{R}_2$ (which exists as $\pi$ is onto) and
joining on the right of $w_1$ and left of $w_2$ bounds the number of pairs
$(w_1,w_2)$ of lengths $(l_1,n-l_1)$ by $b_{l_1+s_r}b_{n-l_1+s'_{r'}}$ for
bounded shifts $s_r,s'_{r'}$. Since $\limsup_{m\to\infty} b_m^{1/m}\le\lambda$,
for every $\varepsilon'>0$ there is $C_{\varepsilon'}>0$ with
$b_m\le C_{\varepsilon'}(\lambda+\varepsilon')^m$ for all $m\ge 0$. Summing over
$0\le l_1\le n$ and $(r,r')\in\mathcal{R}_1\times\mathcal{R}_2$ yields
$a_n\le O_{\varepsilon'}(n)(\lambda+\varepsilon')^n$, so
$\limsup_{n\to\infty} a_n^{1/n}\le\lambda$.
\end{proof}

\begin{lemma}\label{lem:pattern}
Fix a nonempty freely reduced word $B_0\in\ker\pi$ of even length $\ell=|B_0|$.
There exist constants $\eta,c>0$, depending only on $\lambda$ and $\ell$, such
that in each of the three conditioning sets the fraction of words in $S_n$
containing fewer than $\eta n$ contiguous occurrences of $B_0$ (allowing
overlaps) is at most $\exp(-c n)$ for all sufficiently large nonempty spheres.
\end{lemma}

\begin{proof}
Set $D_0=\ell+2b=\ell+24$, which is even, and fix
$\epsilon=\bigl(4 e^2(D_0+\ell)\lambda^{D_0}\bigr)^{-1}\in(0,1/4)$ and
$\eta=\epsilon$. For $n\ge 2/\epsilon$ with $a_n>0$, set
$m=\lfloor\epsilon n\rfloor\ge 1$ and let $a_n^{\mathrm{bad}}$ count conditioned
words $w$ of length $n$ having at most $\lfloor\eta n\rfloor=m$ occurrences of
$B_0$. In any such $w$, choose $m$ distinct interior letter boundaries among the
$n-1$ interior gaps, and at each chosen gap insert
$(c_1 K c_1^{-1})B_0(c_2 K c_2^{-1})$ using the deterministic non-cancelling
connector choices on both sides. Because chosen interior gaps are separated by
at least one original letter of $w$, no cancellation occurs, $\pi$ is unchanged,
and the output $w'$ belongs to the conditioned sphere at length
$n'=n+m D_0\equiv n\pmod 2$.

Every new occurrence of $B_0$ in $w'$ must overlap at least one inserted
interval of length $D_0$, which intersects at most $D_0+\ell-1$ length-$\ell$
windows. Thus $w'$ contains at most $m+m(D_0+\ell-1)=m(D_0+\ell)$ occurrences of
$B_0$. Designating which $m$ occurrences of $B_0$ in $w'$ are the central copies
of the $m$ insertions identifies the $m$ surrounding intervals of length $D_0$
uniquely and recovers both $w$ and the $m$ chosen gaps. Therefore
\[
 \frac{a_n^{\mathrm{bad}}}{a_n}
 \le \frac{a_{n+m D_0}}{a_n}\,
 \frac{\binom{m(D_0+\ell)}{m}}{\binom{n-1}{m}}
 \le \frac{a_{n+m D_0}}{a_n}\,\bigl(2 e(D_0+\ell)\epsilon\bigr)^m,
\]
using $\binom{N}{m}\le(e N/m)^m$, $\binom{n-1}{m}\ge((n-1)/m)^m$, and
$n-1\ge n/2$. Because $n+m D_0\equiv n\pmod 2$, Lemma~\ref{lem:rate} ensures
that $a_{n+m D_0}>0$ for large nonempty spheres and that
$n^{-1}\log(a_{n+m D_0}/a_n)\to \epsilon D_0\log\lambda$. By our choice of
$\epsilon$,
\[
 \limsup_{n\to\infty}\frac{1}{n}\log\frac{a_n^{\mathrm{bad}}}{a_n}
 \le \epsilon\Bigl(D_0\log\lambda+\log\bigl(2 e(D_0+\ell)\epsilon\bigr)\Bigr)
 = -\epsilon(1+\log 2) < -\frac{\epsilon}{2},
\]
so taking $c=\epsilon/2$ gives $a_n^{\mathrm{bad}}/a_n\le\exp(-c n)$ for all
$n\ge N_0$ with $a_n>0$ (where the threshold $N_0$ may depend on $t_0$ in the
fixed-fibre case).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(2)]
Given $A>0$, fix an integer $r\ge 2A$. For $\varepsilon=(\varepsilon_1,\dots,\varepsilon_r)\in\{-1,1\}^r$,
define
\begin{equation}\label{eq:blocks}
 B_\varepsilon=\prod_{j=1}^r \bigl(Q^j K^{\varepsilon_j} Q^{-j} K\bigr)\in F.
\end{equation}
Because $K$ has endpoints $(\ttw{y},\ttw{X})$ and $K^{-1}$ has endpoints
$(\ttw{x},\ttw{Y})$, none of which cancels against $Q$ or $Q^{-1}$, every
$B_\varepsilon$ is freely reduced of the same even length $\ell=r(r+21)$, starts
with \ttw{Q}, ends with \ttw{X}, and satisfies $\pi(B_\varepsilon)=1$. Moreover
$\varepsilon\mapsto B_\varepsilon$ is injective since the letter immediately
following each initial $Q^j$ is \ttw{y} when $\varepsilon_j=1$ and \ttw{x} when
$\varepsilon_j=-1$. Since $(\chi\circ\pi)(K)=1$ and
$(\chi\circ\pi)(Q)=-z^{-d}$ with $d=4$ ($k=2$) or $d=7$ ($k=3$), the crossed
homomorphism identity gives $h_s(K^{\varepsilon_j})=\varepsilon_j h_s(K)$ and
\[
 h_s(B_\varepsilon)=r\,h_s(K)+\sum_{j=1}^r \varepsilon_j v_j(z),\qquad
 v_j(z):=(-z^{-d})^j h_s(K).
\]
Because $h_s(K)\neq 0$ by \eqref{eq:jump} and $d>0$, the $r$ Laurent polynomials
$v_1,\dots,v_r$ have pairwise distinct lowest exponents and are linearly
independent over $\Q$. Fix an integer $m$ strictly exceeding the difference
between the largest and smallest exponents appearing across $v_1,\dots,v_r$. No
two distinct monomials in $\Span_\Q(v_1,\dots,v_r)$ have exponents congruent
modulo $m$, so the images $\bar{v}_1,\dots,\bar{v}_r$ in the quotient ring
$\Q[z^{\pm 1}]/(z^m-1)$ remain $\Q$-linearly independent.

Apply Lemma~\ref{lem:pattern} to $B_0=B_{(1,\dots,1)}$ on nonempty spheres of
length $n\ge\max(N_0,\lceil 2m\ell/\eta\rceil)$. Outside a subset of fraction at
most $\exp(-c n)$, a conditioned word $w$ contains at least $\eta n$ occurrences
of $B_0$. By the pigeonhole principle on start positions modulo $\ell$, for at
least one offset $o\in\{0,\dots,\ell-1\}$ the aligned disjoint intervals
$I_q=[o+q\ell,o+(q+1)\ell-1]\subseteq[0,n-1]$ contain at least
$\lceil\eta n/\ell\rceil$ occurrences of blocks from
$\mathcal{B}=\{B_\varepsilon:\varepsilon\in\{-1,1\}^r\}$.

Fix an offset $o\in\{0,\dots,\ell-1\}$ for which the set $G_{n,o}$ of
conditioned words of length $n$ having at least $\lceil\eta n/\ell\rceil$
aligned $\mathcal{B}$-blocks at offset $o$ is nonempty. Partition $G_{n,o}$ into
equivalence classes by recording the template $\tau(w)=(Q(w),w_{\mathrm{out}})$
consisting of the set $Q(w)$ of all aligned indices $q$ with
$w[I_q]\in\mathcal{B}$ together with all letters of $w$ outside
$\bigcup_{q\in Q(w)} I_q$. Because all $2^r$ blocks in $\mathcal{B}$ share the
same endpoints $(\ttw{Q},\ttw{X})$, the same length $\ell$, and trivial
projection $\pi=1$, replacing $(w[I_q])_{q\in Q(w)}$ by arbitrary elements of
$\mathcal{B}$ preserves free reduction, $\pi(w)$, and the exact template
$\tau(w)$. Thus each template class has size $(2^r)^{|Q(w)|}$ with independent
uniform sign tuples $(\varepsilon^{(q)})_{q\in Q(w)}\in(\{-1,1\}^r)^{Q(w)}$.

Furthermore, since $(\chi\circ\pi)(B_\varepsilon)=1$, the prefix character
weight $(\chi\circ\pi)(w[0..o+q\ell-1])\in\{\pm z^i:i\in\Z\}$ preceding each
$q\in Q(w)$ depends only on the template $\tau$ and not on the signs in earlier
blocks. Modulo $z^m-1$ there are $2m$ possible weights $\pm\bar{z}^i$
($0\le i<m$), so some subset $Q_1\subseteq Q(w)$ of size
$N=|Q_1|\ge |Q(w)|/(2m)\ge\eta n/(2m\ell)\ge 1$ shares a single invertible
prefix weight $\omega_0=\pm\bar{z}^{i_0}$. Freezing all signs outside $Q_1$, the
image of $h_s(w)$ in $\Q[z^{\pm 1}]/(z^m-1)$ takes the form
\[
 \overline{h_s(w)}=C_0+\omega_0\sum_{j=1}^r\Bigl(\sum_{q\in Q_1}\varepsilon_j^{(q)}\Bigr)\bar{v}_j.
\]
By $\Q$-linear independence of $\bar{v}_1,\dots,\bar{v}_r$ and invertibility of
$\omega_0$, hitting any one of the $2m$ possible images of Laurent units $\pm\bar{z}^i$ fixes the
$r$ mutually independent fair-sign sums $S_j=\sum_{q\in Q_1}\varepsilon_j^{(q)}$
uniquely (or has no solution). Each sum satisfies
$\max_{t\in\Z}\Pr(S_j=t)=2^{-N}\binom{N}{\lfloor N/2\rfloor}=O(N^{-1/2})$, so by
independence across $j=1,\dots,r$ and a union bound over the $2m$ unit targets,
the conditional passing fraction in every template class is at most
$2m\cdot O(N^{-1/2})^r=O_r(n^{-r/2})$. Averaging over templates in $G_{n,o}$ and
summing over the $\ell$ offsets $o$ plus $\exp(-c n)$ yields $O_{A,t_0}(n^{-A})$ (taking $r=\lceil 2A\rceil$ and omitting $t_0$ outside the fixed-fibre case)
for all nonempty spheres with $n\ge\max(N_0,\lceil 2m\ell/\eta\rceil)$. Since
the fraction is at most $1$ on the finitely many nonempty spheres with
$1\le n<\max(N_0,\lceil 2m\ell/\eta\rceil)$, adjusting the implied constant
completes the proof for all nonempty spheres of length $n\ge 1$.
\end{proof}

\section{Finite exclusions, positive controls, and reproducibility}\label{sec:data}

We apply Theorem~\ref{thm:main}(1) and Lemma~\ref{lem:end} to thirty-two prior
test words (twenty-six for $k=2$ and six for $k=3$), grouped into sixteen
inverse pairs in Table~\ref{tab:words}. Because
$\langle X,Y,w^{-1}\rangle=\langle X,Y,w\rangle$ and
$\langle P,Q,w^{-1}\rangle=\langle P,Q,w\rangle$, a word $w$ and its inverse
$w^{-1}$ define the exact same family of lift pairs and presentations $S$ in
\eqref{eq:sides}--\eqref{eq:presentation}, and
$h_s(w^{-1})=-(\chi\pi(w))^{-1}h_s(w)$ differs from $h_s(w)$ by a unit of
$\Lambda$.

\begin{table}[ht]
\caption{Thirty-two test words in inverse pairs and values of $h_s(w)$ normalized
up to units $\pm z^j\in\Lambda^\times$. Entries equal to $1$ pass the unit test
and are excluded by Table~\ref{tab:extra}.}\label{tab:words}
\centering
\begin{tabular}{cclll}
\toprule
$k$ & Side & Pair indices & Representative $w$ & $h_s(w)$ up to $\Lambda^\times$ \\
\midrule
$2$ & $\mathcal L$ & $1,5$   & \ttw{PqYxxQpq} & $z-2$ \\
$2$ & $\mathcal L$ & $2,8$   & \ttw{PqYxyQPq} & $1$ \\
$2$ & $\mathcal L$ & $6,3$   & \ttw{QpqYxPq}  & $z^2+z-1$ \\
$2$ & $\mathcal L$ & $7,4$   & \ttw{QpqXXyPq} & $z^4+z-1$ \\
$2$ & $\mathcal R$ & $9,25$  & \ttw{XPqXXy}   & $z^4+z^3-z^2-z+1$ \\
$2$ & $\mathcal R$ & $12,15$ & \ttw{xQpXy}    & $1$ \\
$2$ & $\mathcal R$ & $14,11$ & \ttw{XyQPqx}   & $z^3+z-1$ \\
$2$ & $\mathcal R$ & $16,22$ & \ttw{YxPqYxy}  & $2z-1$ \\
$2$ & $\mathcal R$ & $18,10$ & \ttw{XXyQpx}   & $z^3+z^2-2z+1$ \\
$2$ & $\mathcal R$ & $19,24$ & \ttw{XyXPqYxy} & $z^2-z+1$ \\
$2$ & $\mathcal R$ & $20,23$ & \ttw{xYxPqYxy} & $1$ \\
$2$ & $\mathcal R$ & $21,13$ & \ttw{YXyQpy}   & $2z^2-2z+1$ \\
$2$ & $\mathcal R$ & $26,17$ & \ttw{YxyQPqXy} & $2z-1$ \\
$3$ & $\mathcal L$ & $27,28$ & \ttw{PqYxyQPq} & $2z^2-2z+1$ \\
$3$ & $\mathcal R$ & $30,32$ & \ttw{YxPqYxy}  & $2z^4-2z^3+2z^2-2z+1$ \\
$3$ & $\mathcal R$ & $31,29$ & \ttw{XXyQpXy}  & $z^4-z^3+2z^2-2z+1$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:list}
All thirty-two words in Table~\ref{tab:words} are $s$-admissible on their
assigned sides, and for every word and every lift pair $(C_1,C_2)$ on that side,
the kernel $\ker(f:S\to B_3)$ has nonzero abelianization.
\end{proposition}

\begin{proof}
For each entry, subdividing a three-petal bouquet at one basepoint by the two
generators of $J_s$ together with $\pi(w)$ and applying Stallings folds
\cite[Algorithm~5.4]{stallings1983} gives the two-loop rose on $\{u,v\}$. Since
folding identifies only vertices joined by trivial labels in $H$, this verifies
$\langle J_s,\pi(w)\rangle=H$ (and hence also $\pi(F)=H$). Direct evaluation
from \eqref{eq:table} yields the polynomials in Table~\ref{tab:words}. Thirteen
of the sixteen inverse pairs evaluate to nonunits of $\Lambda$, so
Theorem~\ref{thm:main}(1) rules out a perfect kernel for every lift pair.

For the remaining three $k=2$ pairs $(2,8)$, $(12,15)$, and $(20,23)$, fix a
prime $p$ and specialization $(A,B)\mapsto(a_0,b_0)\in(\F_p^\times)^2$. Let
$D_0\in M_{3\times 2}(\F_p)$ be the evaluated Fox Jacobian of $(x_1,x_2,\zeta)$
with respect to $(u,v)$, and let $E_i\in\F_p^{1\times 2}$ be the evaluated
derivative of $G_i$ on $\mathcal L$ (or $g_i$ on $\mathcal R$). By the chain
rule, every lift word $L_i$ produces an evaluated derivative row
$F_i\in\F_p^{1\times 3}$ solving $F_i D_0=E_i$ (giving $p$ affine solutions per
row at each point in Table~\ref{tab:extra}). Because $\Phi^{-1}\in\operatorname{Aut}(R)$,
$\det M_1$ vanishes identically (respectively lies in $R^\times$) if and only
if $\det(\Phi^{-1}M_1)$ does. Evaluating $M_0$ and $\Phi^{-1}M_1$ at $(a_0,b_0)$
uses $F_1,F_2$ at $(a_0,b_0)$ in both matrices and evaluates $\Phi^{-1}(B_w)$ as
$B_w$ at $(b_0,b_0 a_0^{-1})$. On $\mathcal R$ we divide the first two rows of
$\Phi^{-1}M_1$ by the nonzero units $\Phi^{-1}(\ab{x}_i)(a_0,b_0)\in\F_p^\times$
before taking the determinant.

\begin{table}[ht]
\caption{Evaluated determinant pairs over $\F_p$ across all solutions
$(F_1,F_2)\in(\F_p^3)^2$ of $F_i D_0=E_i$, where $t$ ranges over all of
$\F_p$.}\label{tab:extra}
\centering
\begin{tabular}{ccccc}
\toprule
Index & $p$ & $(a_0,b_0)$ & Pairs $(F_1,F_2)$ & Determinant pairs in $\F_p^2$ \\
\midrule
$2$  & $5$ & $(3,4)$ & $25$ & $\{(t,4):t\in\F_5\}$ \\
$2$  & $5$ & $(4,3)$ & $25$ & $\{(1,t):t\in\F_5\}$ \\
$12$ & $3$ & $(2,2)$ & $9$  & $\{(t,t):t\in\F_3\}$ \\
$20$ & $7$ & $(6,4)$ & $49$ & $\{(t,t):t\in\F_7\}$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:extra} gives the determinant pairs for the displayed
representatives. The inverse words allow exactly the same lift pairs,
so the exclusion for each representative covers its inverse as well. For index $2$, $(3,4)$ forces $\det M_1\neq 0$ and
$(4,3)$ forces $\det M_0\neq 0$ in $R$. For indices $12$ and $20$, the two
determinants either both vanish at $(a_0,b_0)$ (so neither is a unit of $R$) or
are both nonzero (so neither vanishes identically in $R$). Every case
contradicts Lemma~\ref{lem:end}, so $\ker f$ is never perfect, meaning
$(\ker f)_{\mathrm{ab}}=\ker f/[\ker f,\ker f]\neq 0$.
\end{proof}

We next change the marking. The proof of Lemma~\ref{lem:end}
uses only a marked epimorphism with perfect kernel, a free fibre of rank
two in the target and $\Phi^6=1$ once the pencil \eqref{eq:pencil} has been obtained.
The next example realizes both determinant alternatives in that broader
setting. It does not assert a positive lift for either marking in
Definition~\ref{def:markings}. The second example illustrates what can
happen with a third conjugating relation.

\begin{proposition}\label{prop:controls}
Write $B_3=H\rtimes_\ph\langle T\rangle$ with $H=F(u,v)$, $T=a^{-1}$, and
$\ph(u,v)=(uv^{-1},u)$.
\begin{enumerate}
\item \emph{(Width-two nonvacuity of both determinant ends.)} Set
$(g_1,g_2)=(u,v)$, so $(G_1,G_2)=(uv^{-1},u)$ and
$(x_1,x_2)=(uvu^{-1},vu^{-1})$ is a free basis of $H$ with $u=x_1 x_2^{-1}$ and
$v=x_2 x_1 x_2^{-1}$. With $w=1$, taking $(L_1,L_2)=(Y^{-1},X Y^{-1})$ on
$\mathcal L$ gives an isomorphism $f:S\xrightarrow{\sim}B_3$ with
$\det M_0\in R^\times$ and $\det M_1=0$, whereas taking
$(L_1,L_2)=(X Y^{-1},Y X Y^{-1})$ on $\mathcal R$ gives an isomorphism
$f:S\xrightarrow{\sim}B_3$ with $\det M_0=0$ and $\det M_1\in R^\times$.
\item \emph{(Width-three mixed-level isomorphism.)} Take
$g_1=u^2$, $g_2=v^2$, and $g_3=vu^{-1}$, giving targets
$G_1=(uv^{-1})^2$, $G_2=u^2$, $G_3=uvu^{-1}$ and height-zero images
\[
 x_1=u^2 v u^{-1}v u^{-1},\qquad x_2=v^2 u^{-2},\qquad x_3=u^{-1},
\]
which generate an index-two proper subgroup of $H$. With the single height-one
extra word $w=T X_3 T^{-1}$ and left-corridor lifts $C_1=X_1^{-1}X_3^{-2}$,
$C_2=X_3^{-2}$, and $C_3=X_3^{-1}T X_3 T^{-1}$ in $\langle X_1,X_2,X_3,w\rangle$,
the three-relator group
\begin{equation}\label{eq:width3}
 S_3=\langle T,X_1,X_2,X_3\mid T X_i C_i T^{-1}=C_i\ (i=1,2,3)\rangle
\end{equation}
maps isomorphically onto $B_3$ under $(T,X_1,X_2,X_3)\mapsto(T,x_1,x_2,x_3)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), change basis on $F(X,Y)$ to $\hat{u}=X Y^{-1}$ and
$\hat{v}=Y X Y^{-1}$ (inverse change $Y=\hat{v}\hat{u}^{-1}$,
$X=\hat{u}\hat{v}\hat{u}^{-1}$). Both choices in \eqref{eq:equations} eliminate
$Z=1$ and rewrite the first two relations as $T\hat{u}T^{-1}=\hat{u}\hat{v}^{-1}$
and $T\hat{v}T^{-1}=\hat{u}$, matching $B_3=H\rtimes_\ph\langle T\rangle$ under
$f$. At $w=1$ we have $A_w=B_w=(0,0)$, so row $3$ of \eqref{eq:pencil} is
$(0,0,1)$ in $M_0$ and $(0,0,0)$ in $M_1$ on $\mathcal L$ (and the reverse on
$\mathcal R$), while the $2\times 2$ Jacobian of the basis $(L_1,L_2)$ is
invertible over $R$.

For (2), every $x_i$ has even $v$-exponent. Conversely their
subgroup contains $u=x_3^{-1}$, $v^2=x_2u^2$, and
\[
 v u^{-1}v^{-1}=(u^{-2}x_1 u)(v^2)^{-1}.
\]
These generate the kernel of $e_v\bmod 2$. Indeed, as a word is read,
take its prefix representative $r$ to be $1$ or $v$ according to
the parity so far. At each letter $c$ with new representative $r'$,
the factor $rc(r')^{-1}$ is trivial or one of the three displayed
generators or their inverses. The factors telescope to the word when
its final parity is even. This proves the index assertion.
Direct substitution gives $C_i\mapsto G_i$ for all three lifts. In \eqref{eq:width3}, the
$i=1$ relation $T X_3^{-2}T^{-1}=X_1^{-1}X_3^{-2}$ eliminates
$X_1=X_3^{-2}T X_3^2 T^{-1}$, and the $i=2$ relation
$T X_2 X_3^{-2}T^{-1}=X_3^{-2}$ eliminates $X_2=T^{-1}X_3^{-2}T X_3^2$. The
remaining $i=3$ relation is $T^2 X_3 T^{-2}=X_3^{-1}T X_3 T^{-1}$. Under the
invertible basis change $\hat{a}=T^{-1}$, $\hat{b}=X_3^{-1}T^{-1}$ (so
$T=\hat{a}^{-1}$ and $X_3=\hat{a}\hat{b}^{-1}$, with images $f(\hat{a})=a$ and
$f(\hat{b})=u a=b$), this single relation becomes
$\hat{a}^{-1}\hat{b}^{-1}\hat{a}^2=\hat{b}\hat{a}^{-1}\hat{b}^{-1}\hat{a}$,
which simplifies to $\hat{a}\hat{b}\hat{a}=\hat{b}\hat{a}\hat{b}$. Hence
$S_3\cong B_3$ via $f$.
\end{proof}

\clearpage
\subsection*{Limits of the sparsity estimate}

Call a word passing if $h_s(w)$ is a unit. In any of the three sets in
Theorem~\ref{thm:main}(2), write $a_n$ for the total number of reduced
words of length $n$ and $p_n$ for the number passing. A fixed fibre
may have no passing word. For instance, setting $z=1$ and reducing
modulo two makes $h_s$ additive. By \eqref{eq:table} and
Remark~\ref{rem:parity} its value is $e_v\pi$ on $\mathcal L$ and
$(e_u+e_v)\pi$ on $\mathcal R$. Thus no word over $1\in H$ passes.

\begin{proposition}\label{prop:sparsity-limits}
\leavevmode
\begin{enumerate}
\item At $k=2$ on $\mathcal L$, for every $n\ge8$ there is an image $t_n$
with $\langle J_{\mathcal L},t_n\rangle=H$ whose length-$n$ fibre has $p_n/a_n\ge c n^{-25}$ for an
absolute $c>0$.
\item In one fixed admissible fibre for the same marking and side,
for every $m\ge0$ there are $2^m$ passing words $w$ of length $8+44m$
with pairwise distinct subgroups $\langle X,Y,w\rangle\le F$.
Every lift pair for each of these words has nonperfect kernel.
\item Fix either marking and side, and count all words, admissible
words, or words over a single fixed $t_0\in H$. If a word $w_0$ in
that set passes, then along $n\equiv |w_0|\pmod2$,
\[
  \lim_{n\to\infty}p_n^{1/n}=\lim_{n\to\infty}a_n^{1/n}=\lambda>1,
  \qquad \lim_{n\to\infty}(p_n/a_n)^{1/n}=1.
\]
Here $\lambda$ is the corresponding rate in Lemma~\ref{lem:rate}.
\end{enumerate}
\end{proposition}

\begin{proof}
Use index $2$ of Table~\ref{tab:words}, namely $w_*=\ttw{PqYxyQPq}$
at $k=2$ on $\mathcal L$. With $t_*=\pi(w_*)=\ttw{vvUV}$ we have
$x_1^2x_2^{-1}=u$ and $t_*^{-1}x_1x_2^{-1}=v$.
Also $\chi(B_{w_*})=(1+z^{-2},1)$, giving $h_{\mathcal L}(w_*)=-1$.
The reduced word $Y^{n-8}w_*$ still passes since $h_{\mathcal L}(Y)=0$.
Its image $t_n$ differs from $t_*$ by left multiplication in
$J_{\mathcal L}$ and satisfies $e_u(t_n)=3n-25$. Only $Y$ contributes
the maximum $3$ per letter. Hence at most $25$ positions can differ
from $Y$ in any such spelling, giving
$a_n\le\sum_{i=0}^{25}\binom ni7^i=O(n^{25})$.
This disproves a uniform bound with power $26$ over varying fibres.

Put $N=\ker\pi$. On $N$ the Fox row evaluated in $\Z[H]$ is additive
by the product rule \cite[p.~549, (1.2)$'$]{fox1953}, so it kills $[N,N]$.
Throughout $w_*[N,N]$ the image $\zeta=t_*$, both halves $A_w,B_w$
after abelianization and the test value are unchanged. Thus lifts exist,
and the constraints $F_iD_0=E_i$ and determinant formulas of
Proposition~\ref{prop:list} are unchanged. For every lift the two
specializations in Table~\ref{tab:extra} force respectively
$\det(\Phi^{-1}M_1)=4$ at $(3,4)$ and $\det M_0=1$ at $(4,3)$ over
$\F_5$. Neither determinant in Lemma~\ref{lem:end} vanishes identically.

With $[a,b]=aba^{-1}b^{-1}$ and $K$ from \eqref{eq:K}, put
$D_\pm=[K,QK^{\pm1}Q^{-1}]\in[N,N]$. These distinct reduced blocks
have length $44$ and endpoints $\ttw{y},\ttw{q}$. Append any $m$
blocks to $w_*$. Fixed lengths recover the choices. Each resulting
word $w$ is cyclically reduced with endpoints $P,Q^{-1}$. In any
reduced alternating product of nonzero powers of $w$ and nontrivial
words in $\langle X,Y\rangle$ no letters cancel between factors.
The shortest elements of $\langle X,Y,w\rangle$ outside
$\langle X,Y\rangle$ are therefore exactly $w^{\pm1}$. Only $w$ starts
with $P$, proving the distinction in (2).

For (3) return to arbitrary $k,s$. Let $\omega=\chi\pi$, $h=h_s$, and take $B$ respectively to be
$F$, $\pi^{-1}(J_s)$ or $N$. By the proof of Lemma~\ref{lem:rate} the
even spheres of $B$ have root limit $\lambda$. Put
$B_1=B\cap\ker\omega$ and $B_2=\{g\in B_1:h(g)=0\}$. Each step takes
the kernel of a homomorphism to an abelian group, since $h$ is additive
on $B_1$. Equality of subgroup critical exponents also follows from
the amenable quotient theorem on the Cayley tree
\cite[Theorem~1.2 in the preprint]{coulon2024}. We give an elementary
count for exact lengths.

For either marking $D_+\in[N,N]$. Join words by $cD_+c^{-1}$ of
length $b=46$, choosing the first letter $c$ in a fixed order avoiding
cancellation at all four joins. At most four letters are forbidden.
This connector lies in $B_2$ and the original words are recovered at
fixed lengths. For $U=B,B_1,B_2$, write $d_n(U)=|U\cap S_n|$.
Then $d_{m+n+b}(U)\ge d_m(U)d_n(U)$, and $Q^jD_+Q^{-j}$ for $j\ge1$
supplies every even length at least $46$. Hence $d_{2i}(U)^{1/(2i)}$
has a limit $\lambda_U$. Indeed $c_i=d_{2i-b}(U)$ is positive and
supermultiplicative for $i\ge46$. For each $q\ge46$ write large $i=lq+r$
with $46\le r<46+q$. Then $c_i\ge c_q^l$, so $c_i^{1/(2i)}$ tends to
$\sup_{q\ge46}c_q^{1/(2q)}$, finite by $|S_n|\le8^n$.
The fixed shift leaves the limit unchanged.

For either step $U\to U'$ fix a large even $n$ and put $M=d_n(U)$.
Among $M^\ell$ ordered lists of $\ell$ such words, at least
$M^\ell/(\ell+1)^M$ share a multiplicity vector,
since each of its $M$ entries ranges from $0$ to $\ell$. Join any two of
these lists, reversing and inverting the second and inserting connectors
at every gap. Their images cancel in the abelian quotient, giving
\[
 d_{2\ell(n+b)-b}(U')\ \ge\ M^{2\ell}/(\ell+1)^{2M}.
\]
Letting $\ell\to\infty$ first gives $\lambda_{U'}\ge M^{1/(n+b)}$.
Now let even $n\to\infty$. Inclusion gives the reverse inequality,
so $\lambda_{B_2}=\lambda$.

Finally, joining a word of $B_2$ on the left of $w_0$ preserves $h(w_0)$
and the conditioning, since in the admissible case left multiplication
by $J_s$ preserves generation. Thus
$d_{n-|w_0|-b}(B_2)\le p_n\le a_n$ for every sufficiently large $n$
of the stated parity. Taking roots proves both limits.
\end{proof}

\begin{remark}\label{rem:passing-parity}
In fact one passing word suffices for the limits along all nonempty
spheres as $n\to\infty$. For all words or admissible words, prefix a
noncancelling letter of the allowed level to change parity and multiply
$h_s$ by a unit. A fixed fibre at $k=3$ has just one parity.
At $k=2$ take $U_0=\ttw{XXy}$ and $V_0=\ttw{PqYxx}$, with images
$u,v$ and left test values $0,-z$. Then $r=X V_0^2 U_0^{-2}\in N$
has odd length and $h_{\mathcal L}(r)=-z(1+z)=-h_{\mathcal R}(r)$.
Since $\omega(Y)=-z^{-1}$, choose $j\in\Z$ and a sign so that
$g=Y^jr^{\pm1}Y^{-j}$ has
$h_s(g)=\pm\omega(Y)^j h_s(r)=-(1+z)h_s(w_0)$.
Reducing $gw_0$ preserves the projection, flips parity and gives
$-z h_s(w_0)$. The root limit concerns passing words alone and gives
no lower bound for perfect kernels.
\end{remark}
\clearpage

\subsection*{Reproducibility}
To verify every finite calculation in Sections~\ref{sec:intro}, \ref{sec:unit},
\ref{sec:counts}, and \ref{sec:data} independently, represent elements of
$B_3=F(u,v)\rtimes\langle a\rangle$ in normal form $h a^n$ ($h\in F(u,v)$,
$n\in\Z$) using $\Ad_a(u,v)=(v,u^{-1}v)$, represent $\Lambda=\Z[z^{\pm 1}]$ as
sparse integer exponent-coefficient maps and test the $p^3$ rows
$F_i\in\F_p^{1\times 3}$ for
$F_iD_0=E_i$ at each point of Table~\ref{tab:extra}. Each row test leaves
$p$ choices. Pair the survivors and compute the determinants as in
Proposition~\ref{prop:list}. For the folding checks, read both directions
of every subdivided edge, marking the reverse direction by the inverse
letter. Repeatedly merge targets of equally labelled edges with the same
origin and discard duplicate edges. For $J_s$ alone the four cores have
$2,2,3,4$ vertices in the order of Lemma~\ref{lem:twopath}. To check a
split $h=u_1u_2$ without cancellation, read $u_1$ and $u_2^{-1}$ separately
from the base vertex in that core. For each entry in Table~\ref{tab:words},
adjoin $\pi(w)$ to the two generators of $J_s$ and fold again. In each
case this three-generator bouquet must fold to a single vertex with loops
labelled $u$ and $v$.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}